\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=1in,bottom=1in,headsep=.19in]{geometry}
\usepackage{amsmath,amssymb,amsthm,libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdfauthor={Josh Winters},
pdftitle={Integrated obstacle potentials on product networks and optimal tripod covers},
pdfsubject={Electrical networks and metric geometry},
pdfkeywords={effective resistance, obstacle problem, negative type, cut cone, tripod cover}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\ifdefined\pdfglyphtounicode
  \newcommand{\mapdelimiter}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapdelimiter{parenleft}{0028}\mapdelimiter{parenright}{0029}
  \mapdelimiter{bracketleft}{005B}\mapdelimiter{bracketright}{005D}
  \mapdelimiter{floorleft}{230A}\mapdelimiter{floorright}{230B}
  \mapdelimiter{ceilingleft}{2308}\mapdelimiter{ceilingright}{2309}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationtext.1}{2211}
  \mapdelimiter{braceleft}{007B}\mapdelimiter{braceright}{007D}
\fi
\allowdisplaybreaks[1]
\begin{document}
\title[Integrated obstacle potentials on product networks]{Integrated obstacle potentials on product networks\\ and optimal tripod covers}
\author{Josh Winters}
\address{FriendMachine}
\date{31 December 2026}

\begin{abstract}
On a complete network with conductances $a_i a_j$, ground each
available site in turn and integrate the resulting nonnegative
obstacle potentials along a ray of loads. At positive resistance
equilibrium the symmetrized table has strict negative type for
every choice of positive widths, with any number of sites and arbitrary
permanent grounds. We give a sufficient condition for other loads
and exhibit failure on seven inputs for unrestricted positive loads.
For the equilibrium load, if the largest mass on the inputs is at most three
halves of the smallest, the table is a sum of cuts.
For equal conductances at the uniform load and all positive
widths it admits a cover by three-point
pseudometrics whose total quadratic cost attains the lower bound.
We extend the last result to an ordered class of unequal
conductances. The proofs use an area representation, estimates
on a moving boundary and a construction by random assignments.
\end{abstract}
\maketitle

\section{Three questions about an integrated potential}\label{sec:area}

A grounded electrical network with nonnegative voltages gives a
matrix of responses when the choice of ground varies. We study the
geometry of this matrix after integrating over a one-parameter
family of loads. Even for a complete graph with equal conductances,
the widths that specify the ray can break every symmetry between
the vertices.

Our first question is when the symmetric table has negative type,
equivalently when its entries are squared Euclidean distances.
Our second is when it is a sum of cut distances. Background on
these cones can be found in \cite{Deza}. Our third question asks
for a decomposition at a specified cost. For a symmetric nonnegative
table $D$ with zero diagonal define
\[
 Z(D)=2\max_{x\in\Delta}x^\top D x,\qquad
 H(D)=\inf\left\{\sum_l Z(T_l):\ \sum_l T_l\ge D\right\}.
\]
Here $\Delta$ is the probability simplex on the labels,
the comparison is entrywise and the infimum is over finite
families of tripods, meaning pseudometrics with at most three
distinct positions. Evaluation at a maximizing law gives
$Z(D)\le H(D)$. Equality lets one control all nonnegative weighted
sums of the entries by testing just tripods. Indeed a bound
$W\cdot T\le cZ(T)$ on tripods for any fixed nonnegative edge
weights and $c\ge0$ gives $W\cdot D\le cH(D)$ by summation.
This is the comparison behind the graph applications in
\cite{Resistance}. We make no assumption that arbitrary tensor
prices have the representation studied here.

\subsection{Network and load}
Let $V$ have $n\ge2$ sites, $a_i>0$, $A=\sum_i a_i$, and let
the conductance of $ij$ be $a_i a_j$ for $i\ne j$. Its Laplacian is
$L=A\operatorname{diag}(a)-aa^\top$. A subset of sites is
permanently grounded, leaving the nonempty set $P$ of inputs.
Take a positive probability $p$ on $V$, put $d_i=2p_i$, and
assign a positive width $q_i$ to each input. We impose no
normalization on $q$ unless indicated.

For $i\in P$ and $y>0$, let $U^{i}(y)$ minimize
\[
 \tfrac12 U^\top L U-\sum_{j\in P}(d_j-yq_j)U_j
\]
over $U\ge0$ vanishing at $i$ and all permanent grounds. This
is a strictly convex coercive problem on the free coordinates,
since even one ground removes the constant kernel. Set
\[
 G_{ij}=2\int_0^\infty U^i_j(y)\,dy,\qquad
 D=\frac{G+G^\top}{4}\quad(i,j\in P).
\]
We call $G$ the directed table. For $y$ above $\max_{j\in P}d_j/q_j$
the minimizer is zero. On bounded intervals it is bounded and
continuous by coercivity and uniqueness. Common rescaling of all
$a_i$ by $\lambda>0$ divides the tables by $\lambda^2$.
Multiplying $q$ by $\lambda$ divides them by $\lambda$.

\subsection{Equilibrium and earlier bounds}
The effective resistance between different vertices is
$R_{ij}=(1/a_i+1/a_j)/A$. Indeed a unit current from $i$ to $j$
has a voltage solution with entries $1/(Aa_i)$ and $-1/(Aa_j)$
there and zero elsewhere. The mass-one vector $\pi$ with
$R\pi$ constant is determined by
\[
                 2\pi_i=1-(n-2)a_i/A,
\]
as is seen by collecting the nonconstant terms
$(1-2\pi_i)/a_i$. We call this the resistance equilibrium,
which can have negative entries. See \cite{DL} for its relation
to discrete curvature. When $p=\pi>0$ and $n\ge3$, we can
normalize $A=n-2$, giving $a_i=1-d_i$.

Without permanent grounds, let $O(b)$ be the obstacle matrix with
rows for the extra ground at load $b$. The substitution $y=2/t$
and positive homogeneity give
\[
 G=8\int_0^\infty O(tp-q)\,\frac{dt}{t^3}.
\]
Thus $G$ is four times the integral denoted by $F$ in
\cite{Energy}, for normalized widths. Still without permanent grounds, when $p=q=\pi>0$, one has
$D=R$. Indeed with extra ground $i$, $R_{ij}/2$ as a function
of $j$ solves the grounded linear problem at load $\pi$, by
substitution. Multiply by $(2-y)_+$ and integrate.
The resistance cover theorem \cite{Resistance} gives $H(R)=Z(R)$.
The results of \cite{Energy} on more general networks give strict
negative type at equilibrium for normalized $q\ge p/4$, and for
tests on at most six sites at arbitrary positive widths.
Our focus is on varying the widths without a lower bound.

\subsection{Area formula}
Write $s_+=\max(s,0)$. For fixed $y$ set $z_i(y)=\sum_j a_j U^i_j(y)$.
The optimality conditions at $j\in P\setminus\{i\}$ give
\[
  U^i_j(y)=\frac{(d_j+a_jz_i(y)-q_jy)_+}{Aa_j}.
\]
Consequently $z_i(y)$ is the unique nonnegative solution of
\begin{equation}\label{eq:zroot}
  A z_i=\sum_{j\in P\setminus\{i\}}(d_j+a_j z_i-q_j y)_+ .
\end{equation}
The left side minus the right increases with slope at least $a_i$.
The length of the interval $((q_j y-d_j)/a_j,z_i(y))$, taken
as zero if empty, equals $A U^i_j(y)$. Thus for $i\ne j$,
\begin{equation}\label{eq:area}
 \frac{A}{2}G_{ij}
  =\operatorname{area}\{(x,y): y>0,\ x<z_i(y),\
                                      q_jy<d_j+a_j x\}.
\end{equation}
In particular each off-diagonal entry is positive.
We may ignore boundary lines in area calculations. For a
permanent ground set $q_i=\infty$ in minima only.

Theorem~\ref{thm:energy} uses a moving boundary in this plane to
prove strict negative type. Proposition~\ref{prop:seven} limits the
possible extension to other loads. Theorem~\ref{thm:cuts} gives a
cut representation for comparable equilibrium masses.
Theorem~\ref{thm:labels} constructs optimal tripod covers under
an ordering hypothesis that for equal conductances allows every
positive width vector. All of these tests are sufficient conditions.
We make no claim of necessity.

\section{Strict negative type for arbitrary positive widths}\label{sec:energy}

\begin{theorem}\label{thm:energy}
Suppose that after a common positive rescaling of the parameters
$a_i$ we have
\begin{equation}\label{eq:loadwindow}
          0<a_i\le 1,\qquad d_i+a_i\ge 1
          \quad\text{at every site }i.
\end{equation}
For every choice of permanent grounds and positive finite widths on
the remaining labels $P$, the symmetric part of $G$ has strict
negative type. In other words,
\[
       b^\top G b<0\qquad
       \left(0\ne b\in\mathbb R^P,\quad \sum_{i\in P}b_i=0\right).
\]
\end{theorem}

Equivalently, the unscaled parameters must satisfy
$\max_i (1-d_i)/a_i\le 1/\max_i a_i$ for the theorem to apply.
Indeed the upper endpoint on the right is the largest allowed
rescaling factor, hence the easiest one at which to meet the
lower bounds.

\begin{corollary}\label{cor:equilibrium}
The conclusion holds for every product network with strictly positive
resistance equilibrium when the load law is that equilibrium.
For equal conductances the conclusion holds for every positive load law.
\end{corollary}
\begin{proof}
For $n\ge3$ normalize $A=n-2$. At equilibrium $d_i=1-a_i$,
so \eqref{eq:loadwindow} holds. For equal conductances we may take
all $a_i=1$. With two sites the sign follows directly from positivity
of the off-diagonal entries when both sites are inputs.
\end{proof}

We prove Theorem~\ref{thm:energy} in several steps. A point in the
area representation of Section~\ref{sec:area} contributes a rectangle
of entries with its diagonal removed. Its quadratic form can be
positive. We split the integration domain along a common boundary
$x=m(y)$. On one side we control the rows excluded from the rectangle.
On the other side we control the overlap of rows and columns,
using the widths as weights. A comparison of the excluded columns
across the boundary connects the two estimates.

\subsection{Rectangles and their common boundary}

Use the scaling in \eqref{eq:loadwindow}, which preserves the sign.
Assume $|P|\ge2$, as otherwise the claim is vacuous.
Extend $b$ by zero on the permanent grounds and write
$b(S)=\sum_{i\in S}b_i$, with the same convention for $a(S)$.
For $x\ge0$ and $y>0$ put
\[
 c_i(x)=d_i+a_i x,\qquad H(x,y)=\sum_i\min\{q_i y,c_i(x)\}.
\]
Each permanent ground contributes $c_i(x)$. Define $m=m(y)$
and recall the row endpoint $z_i=z_i(y)$ of \eqref{eq:zroot},
written here in terms of $H$,
\begin{equation}\label{eq:boundaryroots}
 H(m,y)+m=2,\qquad
 H(z_i,y)+(c_i(z_i)-q_i y)_+=2\quad(i\in P).
\end{equation}
Indeed, $\sum_i c_i(x)=2+Ax$. As functions of the root variable,
both left sides are at most two at zero and have slopes at least one
and $a_i$, respectively. In the second expression the $i$th term
of $H$ combines with the positive part to give $c_i$.
Thus the roots are unique, nonnegative, continuous, piecewise affine
and nonincreasing in $y$. They vanish for
$y\ge\max_{i\in P}d_i/q_i$. Values at $y=0$ are right limits.

In $\Omega=\{(x,y):x>0,\ y>0,\ H(x,y)<2\}$ put
\[
 \begin{split}
 Y&=(V\setminus P)\cup\{i\in P:q_i y\ge c_i(x)\},\\
 X&=\{i\in P:H(x,y)+c_i(x)-q_i y\ge2\},\\
 M&=P\setminus(X\cup Y).
 \end{split}
\]
The sets $X,Y$ are disjoint and $Y$ contains all permanent grounds.
By \eqref{eq:area} and \eqref{eq:boundaryroots} the rectangle has
rows $P\setminus X$ and columns $P\setminus Y$. For $x>0$ outside
$\Omega$ no row contributes. For $x<0$ every row passes the row
test, and column $i$ contributes a triangle of area $C_i$.
For $i\in P$ write $r_i=d_i-q_i y$ and $t_i=-r_i/a_i$. Put
\[
 C_i=\frac{d_i^2}{2a_i q_i},\qquad
 D_i(y)=\big(z_i-(t_i)_+\big)_+,\quad D_i=\int_0^\infty D_i(y)\,dy .
\]
At fixed $y$, the condition $i\in M$ is $(t_i)_+<x<z_i$ up
to endpoints. The row and column sums of $b$ in the rectangle
are $-b(X)$ and $-b(Y)$, and its common labels are exactly $M$.
Deleting the diagonal therefore gives
\begin{equation}\label{eq:rectscore}
 \frac A2 b^\top G b
  =-\sum_{i\in P}(C_i+D_i)b_i^2
       +\iint_\Omega b(X)b(Y)\,dx\,dy .
\end{equation}
These terms are integrable even when $\Omega$ is unbounded.
For $x\ge\max_i z_i(y)$ all rows are excluded and the product
vanishes, where the maximum is over $P$.

Let $\Omega_1$ be the part with $0<x<m(y)$ and
$\Omega_2=\Omega\setminus\Omega_1$. Write
\[
 h(x,y)=1+a(Y(x,y)),\qquad h_0(y)=h(m(y),y),
 \qquad \sigma(y)=\sum_{\substack{i\in P\\ r_i>0}}d_i ,
\]
using the same column test to define $Y$ on the boundary.
At fixed $y$, $h$ is nonincreasing in $x$ and equals $1+H_x$
almost everywhere. If $z_i<m$, then $H(z_i,y)<2$ and
\begin{equation}\label{eq:shortrow}
 0<\int_{z_i}^{m}h(x,y)\,dx=r_i-(1-a_i)z_i\le r_i.
\end{equation}
We also have, almost everywhere,
\begin{equation}\label{eq:boundaryderiv}
             \sigma(y)\le h_0(y)(m-y m').
\end{equation}
In fact, for the complement $U$ of $Y(m(y),y)$ among all sites,
\[
    h_0m=\sum_{i\in U}(d_i-q_i y),\qquad
    h_0m'=-\sum_{i\in U}q_i .
\]
Each increasing threshold $t_i$ meets the nonincreasing $m$
at most once, so these differentiations are valid away from finitely
many points. Every input with $r_i>0$ lies in $U$.

\subsection{Overlap in the second region}

Put $T=\sum_{i\in M}|b_i|$. We claim that
\begin{equation}\label{eq:widthoverlap}
   \iint_{\Omega_2\cap\{Y\ne\varnothing\}}T^2\,dx\,dy
        \le\sum_{i\in P}D_i b_i^2 .
\end{equation}
If $x>1$, all $c_j(x)>1$ by \eqref{eq:loadwindow}.
When $Y$ is nonempty, replacing $q_i y$ by $c_i(x)$ for any
$i\notin Y$ then makes $H$ exceed two. Hence $M$ is empty.

Fix $0<x<1$. Let $\beta$ be the first $y\ge0$ with
$H(x,y)\ge 2-x$, which exists since $H(x,\infty)=2+Ax$.
This is the threshold for $x\ge m(y)$. At this $x$ the set of
$y>0$ with $i\in M$ is an initial interval of length $s_i$,
possibly zero. Indeed $q_i y<c_i(x)$ and
$H(x,y)+(c_i(x)-q_i y)_+<2$ must both hold, and the two left
sides are nondecreasing in $y$. Put
$L_{ij}=(\min\{s_i,s_j\}-\beta)_+$. For $s_i>\beta$,
\[
 \begin{aligned}
 \sum_{j\in P}q_j L_{ij}
 &\le H(x,s_i)-H(x,\beta)\\
 &\le q_i s_i-(c_i(x)-x)\le q_i s_i .
 \end{aligned}
\]
The first bound integrates $H_y$, counting only labels in $M$.
The second uses continuity at $s_i$ and $c_i(x)\ge x$ from
\eqref{eq:loadwindow}. For $s_i\le\beta$ the sum is zero.
By symmetry of $L_{ij}$ and
$2|b_i b_j|\le b_i^2 q_j/q_i+b_j^2 q_i/q_j$,
\[
       \sum_{i,j\in P}|b_i b_j|L_{ij}
          \le \sum_{i\in P}b_i^2 s_i .
\]
The left side integrates $T^2$ on the whole second region at
this $x$. Integration in $x$ proves \eqref{eq:widthoverlap}.

\subsection{Excluded rows in the first region}

Define the bounded nonincreasing function
\[
 f(y)=\sup_{\substack{v\ge y\\0<\xi<m(v)}}
       \frac{|b(Y(\xi,v))|}{\sqrt{1+a(Y(\xi,v))}},
\]
taking an empty supremum to be zero. Write
$I_k=\iint_{\Omega_k} b(X)b(Y)\,dx\,dy$ for $k=1,2$.
For $\rho=4/9$ we will show
\begin{equation}\label{eq:firstproduct}
    I_1\le \frac34\sum_{i\in P}a_i C_i b_i^2
                 +\rho\int_0^\infty m f^2\,dy .
\end{equation}
Indeed, $i\in X$ requires $x\ge z_i$, and on $\Omega_1$ we
have $\sqrt h\le h/\sqrt{h_0}$. By \eqref{eq:shortrow},
\[
 |I_1|\le \sum_{i\in P}|b_i|\int_0^{d_i/q_i}
                           r_i f(y)/\sqrt{h_0(y)}\,dy .
\]
Since $\int_0^{d_i/q_i}r_i^2\,dy=2d_i a_i C_i/3$, Cauchy--Schwarz
first in $y$ and then in $i$ gives
\[
 |I_1|^2\le \frac23\left(\sum_{i\in P}a_i C_i b_i^2\right)
     \int_0^\infty\frac{\sigma f^2}{h_0}\,dy
 \le \frac43\left(\sum_{i\in P}a_i C_i b_i^2\right)
     \int_0^\infty m f^2\,dy .
\]
For the last bound use \eqref{eq:boundaryderiv} and
$m-y m'=2m-(ym)'$. The integral of $(ym)'$ on every initial
interval is nonnegative, hence so is its integral against the
nonincreasing function $f^2$ by decomposition into level sets.
The arithmetic--geometric mean inequality proves \eqref{eq:firstproduct}.

\subsection{Comparing the excluded columns}

For each input define
\[
  w_i=w_i(y)=
  \begin{cases}
   a_i+d_i/\sigma(y)& r_i>0,\\
   a_i& r_i\le0 .
  \end{cases}
\]
The sum of the increments $w_i-a_i$ is at most one. In particular
$f(y)^2\le\sum_{i\in P} b_i^2/w_i$ by weighted Cauchy--Schwarz
on each candidate set in the supremum.

At a point of $\Omega_2$ put $\alpha=a(Y)$. We claim
\begin{equation}\label{eq:futurecolumns}
 \rho\alpha f^2+b(X)b(Y)\le
      \frac9{20}\mathbf{1}_{\{Y\ne\varnothing\}}T^2+
                 \rho\alpha\sum_{i\in X} b_i^2/w_i .
\end{equation}
This is immediate for empty $Y$. Otherwise every candidate
$S=Y(\xi,v)$ in $f(y)$ contains $Y$, since $v\ge y$ and
$\xi<m(v)\le m(y)\le x$. Put $V=S\setminus Y$,
$u=b(V\cap M)$ and $s=b(Y)$. Since $V\subset X\cup M$ and
$\sum_{i\in V\cap X}w_i\le1+a(V)$, weighted Cauchy--Schwarz gives
\[
   \frac{\alpha b(S)^2}{1+a(S)}
       \le (s+u)^2+\alpha\sum_{i\in X} b_i^2/w_i .
\]
Using $b(X)=-s-b(M)$ and completing the square in $s$ gives
\[
 \begin{aligned}
 \rho(s+u)^2-s^2-b(M)s
    &\le \frac{b(M)^2}{4}
       +\frac{\rho}{1-\rho}\left(u-\frac{b(M)}2\right)^2\\
    &\le \frac{T^2}{4(1-\rho)}=\frac9{20}T^2 .
 \end{aligned}
\]
Here $|2u-b(M)|\le T$. Taking the supremum proves
\eqref{eq:futurecolumns}. If no candidate exists, use
$b(X)b(Y)\le b(M)^2/4$ directly.

For fixed $y$ put $R=(2-\lim_{x\to\infty}H(x,y))_+$, which
is zero if there is a permanent ground. Integrating $H_x$ gives
\[
       m=R+\int_{\{x\ge m:\ H(x,y)<2\}}a(Y)\,dx .
\]
This identity retains the contribution from unbounded sections.
Define
\[
 K_i(y)=R+\int_{\{x\ge m:\ H(x,y)<2,\ i\in X\}}a(Y)\,dx .
\]
Since the row is excluded from $z_i$ onward, we have
\begin{equation}\label{eq:columncost}
 K_i(y)=\big(2-H(\max\{m,z_i\},y)\big)_+
        =\min\{m,(r_i+a_i z_i)_+\}.
\end{equation}
Integrate \eqref{eq:futurecolumns}, use \eqref{eq:widthoverlap},
and bound $R f^2$ by $R\sum_{i\in P}b_i^2/w_i$. It follows that
\begin{equation}\label{eq:secondproduct}
 I_2+\rho\int_0^\infty m f^2\,dy
    \le \frac9{20}\sum_{i\in P}D_i b_i^2+
             \rho\sum_{i\in P}b_i^2\int_0^\infty K_i/w_i\,dy .
\end{equation}

\subsection{The one-label estimate}

\begin{lemma}\label{lem:onecost}
Under \eqref{eq:loadwindow} with $|P|\ge2$, each input $i$ satisfies
\[
 \int_0^\infty K_i/w_i\,dy
      <\frac{99}{80}D_i+\frac94(1-3a_i/4)C_i .
\]
\end{lemma}
\begin{proof}
Fix $i$ and abbreviate $a=a_i$, $d=d_i$, $e=1-a$,
$r=r_i$, $z=z_i$ and $u=d/q_i$. Put
\[
 g=1-e/2,\qquad B=\frac94(1-3a/4)=\frac{9+27e}{16}.
\]
For $y\ge u$, \eqref{eq:columncost} gives
$K_i/w_i\le D_i(y)$. On $0<y<u$, $D_i(y)=z$ and
$w_i\ge a+d/2\ge g$, since $\sigma\le2$ and $d\ge e$.
Write
\[
      J=\int_0^u z\,dy,\qquad C_0=\int_0^u r\,dy=a C_i .
\]
We have $J>0$. At $y=0+$ and $x=0$ the left side of the
row equation in \eqref{eq:boundaryroots} omits the positive
$d_j$ of every other input $j$, and another input exists.
If $B\ge1$, then $K_i/w_i\le z+r/a$ on $(0,u)$ gives the
result since $J+C_i<(99/80)J+B C_i$.

Suppose $0\le e<7/27$. For almost every $y\in(0,u)$ put
$Z=(m-y m')/d$ and $\psi(Z)=Z/(1+Z)$. By
\eqref{eq:boundaryderiv}, $h_0 d Z\ge\sigma\ge d>0$,
whence $h_0 w_i\ge a+1/Z\ge a(1+1/Z)$.
Also $(m-z)_+\le r/h_0$ by \eqref{eq:shortrow}.
Consequently
\[
         K_i/w_i\le z/g+(r/a)\psi(Z).
\]
The tangent bound $\psi(Z)\le4/9+Z/9$ follows from
$(Z-2)^2\ge0$. Integration by parts, using $m\le z+r$, yields
\[
 \begin{aligned}
  \int_0^u r Z\,dy
   &=\int_0^u(2-3y/u)m\,dy\\
   &\le 2J+\int_0^u(2-3y/u)_+r\,dy
     =2J+\frac{28}{27}C_0 .
 \end{aligned}
\]
Combining the tangent bound with $\psi\le1$ gives
\[
 \begin{aligned}
 \int_0^u r\psi(Z)\,dy
    &\le\min\{C_0,\,136 C_0/243+2J/9\}\\
    &< B C_0+\frac{19-59e}{80}J .
 \end{aligned}
\]
For the strict step hold $C_0,J$ fixed. The right side is affine
in $e$. At zero use $136/243<9/16$ and $2/9<19/80$.
At $7/27$ use $B=1$, $19-59(7/27)>0$ and $J>0$.
Finally $a/g\le g$ since $g^2-a=e^2/4$, so
\[
       \frac{19-59e}{80}\le a\left(\frac{99}{80}-\frac1g\right).
\]
Dividing the bound for $\int_0^u r\psi(Z)\,dy$ by $a$ and
adding $J/g$ proves the claim on $(0,u)$. The tail estimate
completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:energy}]
Combining \eqref{eq:rectscore}, \eqref{eq:firstproduct} and
\eqref{eq:secondproduct} gives
\[
 \frac A2 b^\top G b
 \le \sum_{i\in P}b_i^2
 \left[\rho\int_0^\infty K_i/w_i\,dy
        -\frac{11}{20}D_i-(1-3a_i/4)C_i\right].
\]
Each bracket is strictly negative by Lemma~\ref{lem:onecost},
since $\rho=4/9$ and $\rho(99/80)=11/20$.
\end{proof}

\section{The first failure for unrestricted loads}\label{sec:seven}

\begin{proposition}\label{prop:seven}
For an arbitrary positive load law the symmetric part of $G$ has
strict negative type whenever $|P|\le6$. With seven inputs it can
fail to have negative type.
\end{proposition}
\begin{proof}
The identity \eqref{eq:rectscore} used only the area formula and
$\sum_i d_i=2$. If $X$ or $Y\cap P$ is empty, $b(X)b(Y)=0$.
Otherwise at most four inputs belong to $M$ when $|P|\le6$, so
\[
       b(X)b(Y)\le b(M)^2/4\le\sum_{i\in M}b_i^2 .
\]
Integration cancels at most the $D_i$ terms of
\eqref{eq:rectscore}, leaving strict negativity for $b\ne0$.

For seven inputs take no permanent grounds and $t=100$.
The following data specify individual sites, with the last five
identical.
\[
 \begin{array}{c|rrrr}
 i&a_i&q_i&d_i&b_i\\ \hline
 1&t^2&t^2&2-6/t^2&5\\
 2&t&t^5&1/t^2&5\\
 3,\ldots,7&1&1&1/t^2&-2
 \end{array}
\]
Thus $p=d/2$ is a positive probability and $b$ has sum zero.
We give details of the area calculation to certify the sign.

For row $i$ let $B$ consist of $j\ne i$ with
$d_j+a_j z_i-q_j y>0$. On an interval with this set fixed, put
\[
  D_0=\frac{\sum_{j\in B}d_j}{A-a(B)},\qquad
  Q=\frac{\sum_{j\in B}q_j}{A-a(B)} .
\]
Then $z_i=D_0-Qy$ by \eqref{eq:zroot}, and column $j\in B$
has section length $u_j-v_j y$ where
$u_j=d_j/a_j+D_0$ and $v_j=q_j/a_j+Q$.
Starting at $\ell=0$ with all $j\ne i$, the next endpoint is
$h=\min_{j\in B}u_j/v_j$. Remove all minimizers and repeat
from $\ell=h$. No column reenters since $z_i$ is nonincreasing.
The contribution of $[\ell,h]$ to the scaled row sum
$W_i=10^5 t^3 b_i\sum_j G_{ij} b_j$ is
\[
    \frac{10^5 t^3 b_i}{A}(h-\ell)
             \sum_{j\in B} b_j\big(2u_j-(\ell+h)v_j\big).
\]
For clarity, write the successive endpoints using
\[
 \begin{aligned}
 h_1&=\frac{53}{5050000000025000},&
 h_2&=\frac{1999901}{10100010004000000},\\
 h_3&=\frac{20099}{101050000},&
 h_4&=\frac{9997}{50000000},&
 h_5&=\frac1{10000}.
 \end{aligned}
\]
Substitution in the preceding sum gives the following rational
bounds. The last row includes the multiplicity five.
\[
 \begin{array}{c|c|c}
  \text{representative }i&\text{successive endpoints}&
                           \text{scaled row sums}\\ \hline
  1& h_1,h_5&-5<W_1<-4\\
  2& h_3,h_4&-980<W_2<-979\\
  3& h_2,h_3,h_4&1155<5W_3<1156
 \end{array}
\]
Hence $10^5 t^3 b^\top G b>170$. Here $5a_1>A$, so the first
site has negative resistance equilibrium mass. The example
concerns unrestricted positive loads.
\end{proof}

\section{Cuts for comparable equilibrium masses}\label{sec:cuts}

Write $\delta_S(i,j)=|\mathbf 1_S(i)-\mathbf 1_S(j)|$ and
abbreviate singleton cuts to $\delta_i$.

\begin{theorem}\label{thm:cuts}
Take $p=\pi>0$. Put $k=|P|\ge2$,
$d_*=\min_{i\in P}d_i$ and $\Delta_i=d_i-d_*$ for $i\in P$.
For every choice of positive widths, $D$ is a nonnegative sum of
cuts with positive singleton coefficients if
\begin{equation}\label{eq:subset}
 2(|U|-1)\max_{i\in U}\Delta_i\le d(U)-d_*
         \qquad(\varnothing\ne U\subseteq P),
\end{equation}
where $d(U)=\sum_{i\in U}d_i$. In particular it suffices that
\[
      \max_{i\in P} d_i/d_* \le 1+\frac{k-1}{2k-3}.
\]
\end{theorem}
Indeed for $s=|U|\ge2$ this ratio gives
$(2s-3)\max_U\Delta_i\le (s-1)d_*$.
There is no comparison with the masses of the permanent grounds.

\begin{proof}
The case of two inputs is immediate. Otherwise $n\ge3$ and we
normalize $a_i=1-d_i$.
Use $\Omega,X,M,C_i,D_i$ from Section~\ref{sec:energy}, but now
remove the permanent grounds from $Y$. The contribution at a point
of $\Omega$ to $2AD$ is
\[
                  E_{XY}+\sum_{i\in M}\delta_i,
\]
where $E_{XY}$ indicates edges between $X$ and $Y$.
This follows by adding the two directed indicators in
\eqref{eq:area}. Including the part at $x<0$, the total singleton
coefficients available are $C_i+D_i$. We will assign some of
these coefficients to $E_{XY}$ to make it a cut sum. Only finitely
many cuts occur, so their integrated weights also give a cut sum.

When $X$ or $Y$ is empty there is nothing to do. When $M$ is
empty take $\delta_X$. This deals also with $x\ge1$, since
a capped input and any other cap then sum to at least two,
forcing every other input into $X$ when $Y$ is nonempty.
For all $x\ge0$ put $a_*=1-d_*$ and $c_*=d_*+a_*x$.

\smallskip
\noindent\emph{Two identities.}
For $H+c_*<2$ use
\[
 E_{XY}+\tfrac12\sum_{i\in X,j\in M}(\delta_i+\delta_j)
 =\delta_X+\tfrac12\sum_{i\in X,j\in M}\delta_{\{i,j\}},
\]
by checking each pair. For $H+c_*\ge2$ put $r=|M|>0$,
$\theta=\min(1,2/r)$, and take a random subset $Q$ of $X$
with independent inclusion probabilities $\theta$. Now use
\begin{align*}
 E_{XY}+\frac{r(1-\theta)}2\sum_{i\in X}\delta_i
       +\frac{1}{2\theta}\sum_{j\in M}\delta_j
 &=(1-r\theta/2)\delta_X+
   \frac1{2\theta}\sum_{j\in M}\mathbb E\delta_{Q\cup\{j\}} .
\end{align*}
Indeed, two members of $X$ are separated by $Q$ with probability
$2\theta(1-\theta)$, and for a pair in $X\times M$ the sum
of separation probabilities is $1-\theta+(r-1)\theta$.
The other pairs follow directly. In each identity call twice
the singleton coefficient added on the left the charge at that
input. We bound the integrated charge in each region separately.

\smallskip
\noindent\emph{First region.}
Here use a different boundary $m=m(y)$, the root of $H+c_*=2$
or zero if the threshold is already reached at zero. It is
continuous, piecewise affine and nonincreasing. Put
$L_i=\int_0^\infty(m-z_i)_+\,dy$. This counts even the part at $x\ge1$, where no charge occurs.
It is the area of $i\in X$ in the first region, since $H<2$ there and
\eqref{eq:boundaryroots} gives the row test. For $m>0$ put
\[
 U=\{j\in P:t_j<m\},\qquad
 h=a_*+\sum_{j\in V\setminus U}a_j .
\]
The boundary equation and its derivative give, almost everywhere,
\[
 h(m-ym')=d(U)-d_*,\qquad
 h(m-z_i)_+\le(\Delta_i-q_i y)_+ .
\]
For the inequality, when $z_i<m$ the slope of $H+c_*$
from $z_i$ to $m$ is at least $h$. Its increase equals
$\Delta_i(1-z_i)-q_i y$ by the row equation.
Consequently
\begin{equation}\label{eq:reserve}
      L_i\le \Delta_i^2/(2a_* q_i)< C_i .
\end{equation}

An input $i$ can be charged only while $m>0$ and $i\in U$,
an initial interval ending at some $v$. At fixed $y$ there,
a charge from pairing with $j$ requires $j\in U$ and exactly
one of $i,j$ in $X$. Its length is at most
$\max((m-z_i)_+,(m-z_j)_+)$. The sum is at most
$(m-ym')/2$ by \eqref{eq:subset}. Integrating bounds the
first charge by
\[
             \int_0^v m\,dy-\tfrac12v m(v)\le D_i+L_i .
\]
Indeed $m\le D_i(y)+(m-z_i)_++(t_i)_+$ and the convex function
$(t_i)_+$ starts at zero and ends at most at $m(v)$.

\smallskip
\noindent\emph{Second region.}
Fix $0<x<1$ with a nonempty section of $\Omega$.
Write $T$ for the unique time $H(x,T)=2$ (all caps together
sum to more than two). Write $\beta$ for the first time
$H+c_*\ge2$, and $s_i$ for the length of the initial interval
with $i\in M$. Indeed, until cap time $H-q_i y$ is nondecreasing,
and a label capped before $T$ cannot enter $X$ before its cap.
If $\beta=0$ all inputs start in $X$ and stay there.
Otherwise set $\alpha_i=(1-\beta/s_i)_+$, zero for $s_i=0$.
We claim
\[
                     \sum_{i\in P}\alpha_i\le1 .
\]
For an input uncapped at $T$ with $s_i>\beta$, entrance into
$X$ and concavity of $H$ in $y$ give
\[
 q_i s_i=H(x,s_i)-2+c_i\ge c_*(s_i-\beta)/(T-\beta).
\]
The same bound holds if $q_i T=c_i$, using the row equation
at $s_i$ even if $s_i=T$. For inputs capped strictly before
$T$, $c_i=q_i s_i$, so $c_*\alpha_i\le q_i(s_i-\beta)_+$. Thus $c_*\alpha_i$ is bounded by
$q_i$ times the length of the uncapped part of $[\beta,T]$.
Sum and use $H(x,T)-H(x,\beta)=c_*$.

It follows that $\int_\beta^T(r-2)_+\,dy\le\beta$.
Indeed remove the two longest intervals of lengths
$(s_i-\beta)_+$. If a third remains and its $\alpha_i$ is $a$,
the sum of all remaining lengths is at most
$\beta(1-2a)/(1-a)\le\beta$, since each equals
$\beta\alpha_i/(1-\alpha_i)$.
The charge is $(r-2)_+$ in $X$, at most $1+(r-2)_+$ in $M$,
and zero in $Y$. Thus each integrated charge at fixed $x$
is at most $\beta+(s_i-\beta)_+$. When $s_i<\beta$, a label
already in $Y$ at $\beta$ costs nothing, and one in $X$
has spent $\beta-s_i$ in $X$ in the first region. Integration
over $x$ therefore gives a bound of $D_i+L_i$ again.

Halving the sum of the charges leaves at least $C_i-L_i>0$
at every singleton by \eqref{eq:reserve}.
\end{proof}

\section{Optimal covers from signed partitions}

The rest of the paper addresses the cost of a cover. It is useful
to work at every law, even though for equality of costs only a
maximizing law is needed.

Fix a finite label set $I$ and a cut representation
$D=\sum_S w_S\delta_S$, with $w_S\ge0$ and one orientation for
each unordered split. Use formal real vector space generators
$[S]$ subject only to $[I\setminus S]=-[S]$ and $[\varnothing]=0$.
Write $[i]=[\{i\}]$. Let $K_I$ be the cone generated by
$\sum_{B\in\mathcal P}[B]$ over partitions $\mathcal P$ of $I$.
One or two blocks give zero. For a probability $x$ on $I$, put
$m=\max_i(Dx)_i$ and $e_i=m-(Dx)_i$. The \emph{signed condition}
at $x$ in this representation is
\begin{equation}\label{eq:signed}
       \sum_S w_S(1-2x(S))[S]+\sum_i e_i[i]\in K_I .
\end{equation}
It is independent of orientation.

\begin{lemma}\label{lem:signed}
If \eqref{eq:signed} holds at a maximizer for $Z(D)$, then
$H(D)=Z(D)$. At any fixed law the condition is preserved by
adding singleton cuts with nonnegative weights.
\end{lemma}
\begin{proof}
At a maximizer the directional derivatives towards point masses
give $x_i e_i=0$ for all $i$ and $m=x^\top Dx$. Thus
$\widehat D=D+\sum e_i\delta_i$ has constant potential $m$
at $x$, and the left side of \eqref{eq:signed} is exactly its
signed cut sum.

In a partition expression for that vector, cancel complementary
blocks as follows. When two partitions contain $B$ and $I\setminus B$
respectively, use the smaller of their coefficients to replace
equal amounts of the two partitions by their union with the two
blocks deleted. This is again a partition. To see termination, first
drop terms of at most two blocks, then eliminate opposite occurrences
one split at a time. Each operation on a fixed split exhausts at
least one term containing it, and the merged term contains neither
orientation of that split. It uses only existing blocks, so a split already processed
cannot reappear in both orientations. After cancellation, each
surviving block has mass strictly below half by the sign on the
left of \eqref{eq:signed}. One symbol per nontrivial unordered split
forms a basis. Comparing coefficients now writes
$\widehat D$ as a sum of balanced cuts and nonnegative multiples
of stars
\[
                  \sum_{B\in\mathcal P}\frac{\delta_B}{1-2x(B)} .
\]
Here cuts of mass half, invisible in the signed sum, are retained
with their original coefficients. By the star reduction
\cite[Lemma~5]{Resistance}, each such star is a sum of tripods
with constant potential at $x$, including when some block masses
are zero. We supply a proof of the reduction below. Balanced cuts already have this property.
These tripods are cut sums by the triangle inequalities, so $x$
maximizes each quadratic form, since $v^\top\delta_S v=-2v(S)^2$
for $\sum_i v_i=0$. The cover therefore costs $2m$.

For a singleton addition $r\delta_i$ the potential changes by
$r x_i$ everywhere plus $r(1-2x_i)$ at $i$. Thus the vector in
\eqref{eq:signed} changes by
$(m_{\rm new}-m-rx_i)\sum_j[j]$. For $x_i\le1/2$ this coefficient
is nonnegative. For $x_i>1/2$ the triangle inequality gives
$(Dx)_j-(Dx)_i\ge(2x_i-1)D_{ij}$ for each $j\ne i$, so a maximum
is attained elsewhere and the coefficient is zero. The one-label
case is trivial.
\end{proof}

\subsection*{A direct star reduction}
Here is a short proof of the reduction used above. Number the
blocks $1,\ldots,N$, let $y_i$ be their masses and put
$u_i=1-2y_i>0$. Write $X_i$ and $X_{ij}$ for the cuts at
block $i$ and at the union of blocks $i,j$ respectively.
The star $S=\sum_i X_i/u_i$ has constant potential because
the extra contribution on block $i$ is $(1-2y_i)/u_i=1$.
For $N=3$ it is a tripod. For $N\ge4$ put
\[
 v_{ij}=u_i+u_j-1,\quad
 L=\frac{(N-2)(N-3)}2+\sum_{i<j}(-v_{ij})_+ .
\]
We claim
\[
 LS=\sum_{i<j}\left(X_{ij}
   +(v_{ij})_+\sum_{k\ne i,j}\frac{X_k}{u_k}
   +(-v_{ij})_+\left(\frac{X_i}{u_i}+\frac{X_j}{u_j}\right)\right).
\]
Indeed $\sum_{i<j}X_{ij}=(N-2)\sum_i X_i$ by counting separated
pairs. The remaining coefficient of $X_i/u_i$ is
\[
 \sum_{a<b,\ a,b\ne i}v_{ab}+\sum_{a<b}(-v_{ab})_+
 = L-(N-2)u_i
\]
by $\sum u_i=N-2$. For $v_{ij}>0$ the summand is $v_{ij}$
times the star after merging the two blocks. For $v_{ij}=0$
it is a balanced cut. For $v_{ij}<0$ it is $-v_{ij}$ times
the star on block $i$, block $j$ and their joint complement,
whose third denominator is $-v_{ij}$. Induction proves the
reduction, also with zero block masses.

\subsection*{Random assignments}
\begin{lemma}\label{lem:lift}
Let a random map $\phi:I\cup J\to I$ fix $I$ pointwise, where
$J$ consists of new labels. Give $D'_{ij}=\mathbb E D_{\phi(i),\phi(j)}$
the inherited representation by inverse images of cuts. For
each split $S$ of positive weight put $B=\phi^{-1}S\cap J$.
Suppose for every $j\in J$ and every family $\mathcal A\subseteq2^J$
closed upwards under inclusion that
\[
 \operatorname{Cov}(\mathbf1_{j\in B},\mathbf1_{B\in\mathcal A})\ge0 .
\]
Then \eqref{eq:signed} for $D$ at $y_i=\mathbb E\,x(\phi^{-1}i)$
implies the condition for $D'$ at $x$.
\end{lemma}
\begin{proof}
For a given split write $u(B)=x(S)+x(B)$ and
$I_i=\mathbf1_{\phi(i)\in S}$. Expanding the distance between
two bits gives
\[
 \mathbb E(Dy)_{\phi(i)}-(D'x)_i
       =2\sum_S w_S\operatorname{Cov}(I_i,u(B)).
\]
The right side is nonnegative, and zero on old labels. Therefore
the maximum potential is unchanged.

Pull back the old partition expression by $\phi$ and average.
Split the deficit term for each fiber $L$ into singletons by
adding a nonnegative multiple of $\sum_{i\in L}[i]-[L]$,
a partition vector. This gives the mean old deficits at the
assigned labels. For a fixed cut, with $\mu$ the law of $B$,
the missing correction to the first sum of \eqref{eq:signed} is
\[
       \sum_B f_B[S\cup B],\qquad
       f_B=2w_S\mu(B)(\mathbb E u-u(B)).
\]
The coefficients sum to zero and have nonpositive sum on every
upward closed family, by hypothesis. Hence they admit a transport
from positive to negative coefficients along inclusions $B\subset C$.
Indeed the upward closure of any set of sources contains at least
their total supply in demand. This is the max-flow min-cut criterion
with infinite capacities on inclusion edges.

For each unit of this transport add the partition vector
\[
               [S\cup B]-[S\cup C]+\sum_{i\in C\setminus B}[i].
\]
The extra singleton coefficient at $i\in J$ is
$-\sum_{B\ni i} f_B=2w_S\operatorname{Cov}(I_i,u(B))$,
exactly the required increase of its deficit from this split.
Summing proves the claim.
\end{proof}

In particular one can adjoin a label with distances $D\beta$ to
the old labels for any probability vector $\beta$, and then add
a singleton arm. The covariance assumption for one new label is
automatic. It also allows dependence. Start with independent choices
of hosts and let new labels copy current labels according to fixed
probabilities, using fresh independent choices at each update.
For a fixed split, the conditional probability of a copied bit being
one is increasing in the current bits. Comparing it to one minus
an independent uniform variable realizes the bits as increasing
functions of independent coordinates. Such functions have
nonnegative covariance, by conditioning successively and using
the one-coordinate identity
$2\operatorname{Cov}(f(U),g(U))=
\mathbb E[(f(U)-f(U'))(g(U)-g(U'))]$
for independent copies $U,U'$.

\section{Ordered extensions and the signed condition}\label{sec:labels}

We construct a single cut representation that works for every
probability law. The order in which labels are added depends on
the network and the widths alone. We first give a matrix criterion
that allows us to integrate the area formula before choosing the
probabilities for the extensions.

\begin{lemma}\label{lem:ordered-test}
Let a symmetric table with zero diagonal on a finite ordered list
have entries
\[
 D_{ij}=z_i+z_j+h_{ij}\quad(i\ne j),\qquad h_{ii}=0,\qquad z_i>0.
\]
Fix positive weights $q_i$. For each suffix of length at least two
write $r,m$ for its first and last labels and $J$ for the suffix
with $r$ removed. Suppose for every such suffix that
\begin{align}
 z_r+h_{rm}&\ge z_k+h_{km} &&(k\in J), \label{eq:arm-order}\\
 2R_{jk}&:=h_{rm}-h_{km}-h_{rj}+h_{kj}\ge0 &&(j,k\in J),
 \label{eq:gap-order}\\
 \sum_{j\in J}q_j R_{jk}&<q_k z_k &&(k\in J). \label{eq:gap-column}
\end{align}
Then one can construct the table from the last label by adjoining
successive random labels, each with a positive singleton arm.
\end{lemma}

\begin{proof}
Put $S=\operatorname{diag}(z_j)_{j\in J}$. In the norm
$\|v\|=\sum_{j\in J}q_j|v_j|$ the nonnegative matrix $RS^{-1}$
has operator norm strictly below one by \eqref{eq:gap-column}.
Consequently
\[
 (S-R)^{-1}=S^{-1}\sum_{\nu\ge0}(RS^{-1})^\nu
\]
is nonnegative with positive diagonal. Normalize
$(S-R)^{-1}\mathbf 1$ to a probability vector $\beta$.
Then $(S-R)\beta=\lambda\mathbf 1$ for some $\lambda>0$.
For every $j\in J$ we have
\[
 D_{rj}-\sum_{k\in J}\beta_kD_{kj}
 =z_r+h_{rm}-\sum_{k\in J}\beta_k(z_k+h_{km})+2\lambda .
\]
Indeed the zero diagonal supplies the term $2z_j\beta_j$
in the subtraction, which combines with $-2(R\beta)_j$.
The right side is positive by \eqref{eq:arm-order} and independent
of $j$. Use $\beta$ for the new label and this constant for its arm.
Iterating over the suffixes proves the claim.
\end{proof}

\begin{theorem}\label{thm:labels}
Take the positive resistance equilibrium as the load, $p=\pi>0$.
The table $D=(G+G^\top)/4$ admits a cut representation satisfying the
signed condition at every probability law, and $H(D)=Z(D)$,
in each of the following cases.
\begin{enumerate}
\item The $d_i$ are constant on the inputs. The widths are arbitrary
and any number of permanent grounds is allowed. In particular this
covers equal conductances with the uniform load in every order.
\item There is at most one permanent ground. Assume at least two inputs.
Normalize the input widths to sum to one and put $d_P=\sum_{i\in P}d_i$.
In order of nondecreasing $d_i$, suppose
\begin{equation}\label{eq:ordered-ratios}
 \frac{q_i}{d_i}\ \text{is nondecreasing},\qquad
 \frac{1-q_i}{d_P-d_i}\ \text{is nonincreasing}.
\end{equation}
\end{enumerate}
The same conclusions hold under the section hypothesis below.
Impose the hypotheses on each full input list before restriction.
The conclusions hold for principal restrictions, and for finite
nonnegative sums of such restrictions to a common label set $I$
when the induced orders on $I$ agree and the width vectors
restricted to $I$ are proportional.
\end{theorem}

In the first case order the inputs by nondecreasing width.
In the second case one may take $q_i$ proportional to
$d_i-\epsilon$ for $0\le\epsilon<\min_{i\in P}d_i$.
Indeed, up to a common positive factor, the ratios are then
$1-\epsilon/d_i$ and $1-(|P|-1)\epsilon/(d_P-d_i)$.
Normalize each summand separately for the prefix test.
This normalization is harmless since rescaling
all finite widths by a common factor rescales the area by its
reciprocal.

\subsection{Horizontal sections}
With at most two input labels the result is immediate from
singleton additions to the zero table. Henceforth take $n\ge3$,
$p=\pi>0$ and normalize $A=n-2$, so $a_i=1-d_i$.

Fix $x>0$ in \eqref{eq:area}, write $t=y$, and put
\[
 c_i=d_i+(1-d_i)x,\qquad
 B=2-\sum_{i\notin P}c_i,\qquad
 F(t)=\sum_{i\in P}\min(c_i,q_i t).
\]
Skip $B\le0$. Since $\sum_i c_i=2+Ax>2$, there is a unique
$T>0$ with $F(T)=B$, and $F$ is strictly increasing up to $T$.
On $0<t<T$ use only input labels in the sets
\[
 X=\{i\in P:F(t)+c_i-q_i t\ge B\},\qquad
 Y=\{i\in P:q_i t\ge c_i\},\qquad M=P\setminus(X\cup Y).
\]
Thus the permanent grounds have already been accounted for in $B$.
The sets $X,Y$ are disjoint and increasing in $t$. Indeed until
$i$ is capped, $F(t)-q_i t$ is nondecreasing, and if $i$ is
capped before $T$, the row inequality fails at its cap time.
Write $s_i$ for the length of the initial interval on which
$i\in M$, allowing $0$ and $T$.

Let $\delta_i$ denote the singleton cut and $E_{XY}$ the indicator
of unordered pairs with one endpoint in $X$ and the other in $Y$.
The section of $2AD$ is
\begin{equation}\label{eq:ordered-section}
 \sum_{i\in P}s_i\delta_i+h,\qquad h=\int_0^T E_{XY}\,dt .
\end{equation}
In fact for distinct $i,j$ the sum of the two directed indicators
is $\mathbf 1_{i\in M}+\mathbf 1_{j\in M}+E_{XY}(i,j)$.
At $x<0$ all rows pass, giving just singleton cuts.
If $B\le2\min_{i\in P}c_i$, then whenever $Y$ is nonempty it
contains just one label $j$, since $F(t)<B$. For every other
label $i$ we have $F(t)+c_i-q_i t\ge c_j+c_i\ge B$, so that
$E_{XY}=\delta_j$. Thus these sections also give singleton cuts.
This includes all $x\ge1$.

\smallskip
\noindent\emph{Section hypothesis.}
In one fixed order $0,\ldots,m$ of the inputs, for every section
with $B>2\min_{i\in P}c_i$ we require $c_0=\min_{i\in P}c_i$,
$X$ a prefix and $Y$ a suffix throughout $0<t<T$.

\smallskip
For constant input caps both set conditions follow from the width
order. To verify them in the second case of the theorem, recall
that $0<x<1$. The ratios $q_i/d_i$ and the $q_i$ are
nondecreasing, so $c_i/q_i=x/q_i+(1-x)d_i/q_i$ is nonincreasing.
This gives the suffix condition. If $j\in X$, then $F(t)\le t$
and, writing $g$ for the number of grounds,
\[
 (1-q_j)t\ge B-c_j
  =(1-x)(d_P-d_j)+(1-g)x\ge (1-x)(d_P-d_j).
\]
For $i<j$, the second ratio in \eqref{eq:ordered-ratios} gives
\[
 (d_P-d_j)(q_j-q_i)\ge(1-q_j)(d_j-d_i).
\]
It follows that $(q_j-q_i)t\ge c_j-c_i$, so $i\in X$.

\begin{proof}[Proof of Theorem~\ref{thm:labels}]
A one-label table is zero and on two labels any nonnegative table
with symmetric off-diagonal entries and zero diagonal is a
singleton cut times a scalar. Assume at least three labels remain.
Fix the ordered sublist $I$ to be retained, possibly all of $P$.
The functions $F,X,Y$ still use the full input list. We show how
to reserve part of the singleton weights in \eqref{eq:ordered-section}
to meet Lemma~\ref{lem:ordered-test} on $I$.

Sections giving only singletons can be set aside. Do the same
if $X\cap I$ and $Y\cap I$ are never simultaneously nonempty
for a positive length of time. In each remaining section let $u$
be the first entrance into $X$ on the full list. By the prefix
condition it is an entrance by label $0$. Since $B>2c_0$,
\[
 0<u<T,\qquad F(u)+c_0-q_0u=B.
\]
In particular all $s_i$ are positive. Let $m'$ be the last label
of $I$, and put
\[
 \ell=\max\{u,c_{m'}/q_{m'}\},\qquad b=B-F(\ell).
\]
The suffix condition makes $m'$ the first retained label to be
capped, possibly in a tie. Thus $\ell<T$ and the restriction of
$E_{XY}$ to $I$ vanishes before $\ell$. Keep the arms
\[
 z_i=\min(s_i,u)+(s_i-\ell)_+,\qquad i\in I,
\]
and set aside the nonnegative remainder $s_i-z_i$.
This choice accounts for restrictions that omit the first
capped label of the full list.

The sequence $z_i+h_{im'}$ is nonincreasing on $I$. To see this,
integrate the contribution at each $t$. Before $u$ it equals
$\mathbf 1_{i\notin Y}$ since $X$ is empty. Between $u$ and
$\ell$ it is zero. After $\ell$ we have $m'\in Y$, so the
contribution equals $\mathbf 1_{i\in M}+\mathbf 1_{i\in X}
=\mathbf 1_{i\notin Y}$. This proves \eqref{eq:arm-order} for
every suffix of $I$.

Take such a suffix, with endpoints $r,m'$. The integrand of
$2R_{jk}$ in \eqref{eq:gap-order} vanishes unless both $X,Y$
meet the suffix. When both do, $r\in X$ and $m'\in Y$, so it is
\[
 \mathbf 1_{k\notin X}\mathbf 1_{j\notin Y}
 +\mathbf 1_{k\in Y}\mathbf 1_{j\in X}.
\]
This proves nonnegativity. For the doubled column sum
$2\sum_{j\in J}q_jR_{jk}$ the rate is zero before $\ell$.
Thereafter we can bound it by summing this expression over
all $j\in P$ with weights $q_j$. As
$F'(t)=\sum_{j\notin Y,\ j\in P}q_j$ almost everywhere and
$X\cap Y=\varnothing$, the resulting bounds are $0$ on
$k\in X$, $F'(t)$ on $k\in M$, and $2F'(t)$ on $k\in Y$.

For $s_k\ge\ell$, label $k$ contributes $q_k(\ell-u)$ to
$F(\ell)-F(u)$. Consequently
\begin{equation}\label{eq:reserved-column}
 b\le c_0-q_0u-q_k(\ell-u)<c_k-q_k(\ell-u).
\end{equation}
If $k$ enters $Y$ and $s_k\ge\ell$, then $q_k s_k=c_k$,
so \eqref{eq:reserved-column} gives $b<q_k z_k$.
If $k$ enters $Y$ earlier than $\ell$, necessarily $\ell=u$,
so $z_k=s_k$ and $b=c_0-q_0u<c_k=q_k z_k$.
In either case the doubled column sum is at most
$2(F(T)-F(\ell))=2b<2q_k z_k$.

For a label that never enters $Y$ the column sum is zero if
$s_k\le\ell$. Otherwise $F(s_k)+c_k-q_k s_k=B$ by continuity
at entrance into $X$. This equality also holds if $s_k=T$,
since remaining in $M$ up to $T$ forces $q_kT=c_k$.
The doubled column sum is therefore at most
\[
 F(s_k)-F(\ell)=b-c_k+q_k s_k<q_k z_k,
\]
again by \eqref{eq:reserved-column}. This proves
\eqref{eq:gap-column}.

The quantities integrated here are measurable, since the section
endpoints are obtained from finitely many linear inequalities in
$(x,t)$. All retained arms, gaps and discarded singleton weights
are nonnegative and bounded in integral by the sum of the finite
pair entries in the area formula. Integrate the retained data
with factor $1/(2A)$ and take any indicated nonnegative sum.
Conditions \eqref{eq:arm-order}--\eqref{eq:gap-column} are linear
in these data, and proportional width vectors give the same
column tests. The strict inequalities and positive arms persist
if any summand of positive weight has retained sections of
positive measure. Apply Lemma~\ref{lem:ordered-test} to the
combined table and restore the discarded singleton cuts. If no
sections contribute, only the singleton cuts are needed.
To see the induction explicitly, the zero table on any label set,
in particular the initial one-label table, satisfies the signed
condition at every law. Lemma~\ref{lem:lift} preserves this
property at each one-label extension by taking the induced old law.
Lemma~\ref{lem:signed} preserves it at every singleton addition,
including the final restoration. Thus the resulting representation
works for every law, and Lemma~\ref{lem:signed} gives $H(D)=Z(D)$.
\end{proof}

The compatibility conditions concern the matrix test before the
random labels are constructed. The maximum potential in the
signed condition need not be additive under mixtures or preserved
under restriction. The argument gives no general closure under
these operations for arbitrary tables satisfying the signed
condition, and makes no assertion for unordered sections of
general product networks.

\section*{Research process}
Josh Winters directed this research. AI agents developed the
mathematical arguments, wrote and tested code, and prepared the
manuscript using OpenAI Codex. GPT-6.3 Astra, Claude Opus 5.6 and
Claude Fable 5.2 reviewed drafts. AI agents revised the proofs and
checked the calculations. The ancillary file
anc/check.py checks the seven-input example with exact rational arithmetic. Run it with Python 3.10
or later. No formal verification or human understanding or
verification of the mathematics is claimed.

\end{document}